\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage[margin=1in]{geometry}
\definecolor{ink}{RGB}{12,66,109}
\usepackage[colorlinks=true,urlcolor=ink,citecolor=ink,linkcolor=ink]{hyperref}
\hypersetup{pdfauthor={Christopher D. Long},
  pdftitle={Sharp Parameter Bounds and Nonexistence Results for the Riemann Hypothesis of Formal Weight Enumerators},
  pdfkeywords={Riemann hypothesis analogue, zeta polynomials, formal weight enumerators, MacWilliams transform, nonexistence, exact certificates}}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\M}{\mathcal M}
\newcommand{\eps}{\varepsilon}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title{Sharp Parameter Bounds and Nonexistence\\
Results for the Riemann Hypothesis\\
of Formal Weight Enumerators}
\author{Christopher D. Long}
\date{December 6, 2026}
\begin{document}
\maketitle

\begin{abstract}
We prove a sharp upper bound on the parameter in Duursma's analogue
of the Riemann hypothesis for normalized MacWilliams eigenpolynomials
even in the second variable. If the zeta polynomial is nonconstant
and all its zeros lie on $|T|=q^{-1/2}$, then $q\le4+2\sqrt3$.
At equality the unique such enumerator is $(x^2+(q-1)y^2)^2$.
We answer four existence questions of Chinen. At $6+2\sqrt5$
only the quadratic generator satisfies the hypothesis, vacuously.
At $4+2\sqrt2$, $2+2/\sqrt5$ and $8+4\sqrt3$ no normalized
anti-invariant in the specified rings satisfies it.
We use differential descent and odd moments of translated reciprocal
roots. At $2+2/\sqrt5$ we descend to first weight two. An analytic
estimate then covers degrees at least $100$, and exact certificates
cover the $45$ smaller admissible degrees. An appendix gives a
coefficient test for either sign.
\end{abstract}
{\small\noindent\textbf{Keywords.} Riemann hypothesis analogue, zeta polynomials, formal weight enumerators, MacWilliams transform, nonexistence, exact certificates.\par}

\section{Four existence questions}

Duursma's zeta polynomial for linear codes \cite{D} extends to
homogeneous polynomials with complex coefficients. For a real parameter
$q>0$, $q\ne1$, put $a=q-1$ and $s=\sqrt q$. We consider
\[
 W(x,y)=x^n+\sum_{i=d}^n A_i x^{n-i}y^i,\qquad
 A_d\ne0,\quad d\ge2,\qquad
 W^{\sigma_q}:=W\left(\frac{x+ay}{s},\frac{x-y}{s}\right)
 =\eps W
\]
with $\eps\in\{1,-1\}$. We call $d$ the first weight. The zeta polynomial
$P=P_W$ has degree at most $n-d$ and is determined by
\begin{equation}\label{eq:def}
 \frac{W(x,y)-x^n}{a}=[T^{n-d}]\frac{P(T)(y(1-T)+xT)^n}{(1-T)(1-qT)}.
\end{equation}
The classical Riemann hypothesis places the nontrivial zeros of
$\zeta(u)$ on $\operatorname{Re}u=1/2$. Under $T=q^{-u}$ this line
maps to $|T|=1/s$. In Duursma's analogue for self-dual codes
\cite[Definition~4.1]{duRH} this circle is the proposed locus of the zeta zeros.
We say that $W$ satisfies RH if every zero of $P$ lies there.
A nonzero constant $P$ satisfies RH vacuously. This distinction
affects the answer to Chinen's first existence question.
For the main results $W$ is divisible by two, meaning $W(x,-y)=W(x,y)$.
We impose neither extremality nor coefficient positivity.

\begin{mainthm}\label{thm:upper}
Set $q_0=4+2\sqrt3$ and $G=x^2+ay^2$. For $q>q_0$ the only $W$
as above divisible by two and satisfying RH is $G$. At $q=q_0$ the
complete list is $G,G^2$, with zeta polynomials $1,(1-sT)^2/3$.
\end{mainthm}

For $q>1$ write
\[
 \Phi_\ell=\tfrac12\big((x+i\sqrt a\,y)^\ell+(x-i\sqrt a\,y)^\ell\big).
\]
At $q=6+2\sqrt5$ Chinen's invariant ring is $\C[G,\Phi_5]$
\cite[Theorem~2.2]{C1}. Chinen exhibited extremal failures of RH and
asked whether any member satisfies it \cite[Problem~4.3]{C1}.
Since $6+2\sqrt5>q_0$, Theorem~\ref{thm:upper} gives exactly one
normalized positive-degree example, $G$. In particular there is no example
with nonconstant zeta polynomial.

Chinen's other three questions concern formal weight enumerators
with \emph{negative} sign \cite[Definition~1.2 and Problem~6.2(ii)]{C2}.
All problem numbers here refer to the specified preprints.
The three parameters appear in the following table.
\begin{equation}\label{eq:angles}
\begin{array}{ccc}
m&j&q=\sec^2(j\pi/m)\\[2pt] \hline
8&3&4+2\sqrt2\\[2pt]
10&3&2+2/\sqrt5\\[2pt]
12&5&8+4\sqrt3
\end{array}
\end{equation}
For each row, the negative part of $\C[G,\Phi_m]$ is $\M_m^-=\Phi_m\C[G,\Phi_m^2]$.

\begin{mainthm}\label{thm:negative}
For each row of \eqref{eq:angles}, no normalized homogeneous member of
$\M_m^-$ satisfies RH.
\end{mainthm}

The full algebras contain $G$ in the positive part. For the primitive
generators $\Phi_m$, the three failures are recorded in
\cite[Table~1]{KY} and follow from the classification in
\cite[Theorem~1.1]{KY}. Theorem~\ref{thm:negative} treats arbitrary
homogeneous combinations, including those with cancellations at low
weights. We make no assertion here about the corresponding smaller
conjugate parameters.

The main idea is to lower $d$ to two while preserving RH. The missing odd
weights then prescribe odd power sums of translated reciprocal zeta roots.
The largest available moment gives Theorem~\ref{thm:upper} and the cases
$m=8,12$. For $m=10$ the first and third moments instead bound $|P(0)|$,
which makes $W$ too close to $1$ at a forced zero in large degree.
We give the finite part of that proof in Section~\ref{sec:finite}.

\section{Normalization and descent}

We recall the signed functional equation and Duursma's normalized weight
identity \cite[Proposition~2.2 and (2.1)]{KY}. For clarity we derive
both in the normalization of \eqref{eq:def}, including odd $n$.

\begin{lemma}\label{lem:fe}
Let $N=n-d$, $D=n+2-2d$ and $p_k=[T^k]P(T)$. Then
\begin{equation}\label{eq:fe}
 p_0=\frac{A_d}{a\binom nd}\ne0,\qquad P(1)=1,\qquad
 P(T)=\eps(sT)^D P(1/(qT)),\qquad \deg P=D\ge0.
\end{equation}
With $b_i=A_i/(a\binom ni)$ one has
\begin{equation}\label{eq:norm}
 \sum_{i=d}^n b_i v^{i-d}\equiv
 \frac{P(v/(1+v))}{(1+v)^{d-1}(1-av)}\pmod {v^{N+1}}.
\end{equation}
\end{lemma}

\begin{proof}
The coefficient of $x^{n-i}y^i$ in \eqref{eq:def} gives
$b_i=[T^{i-d}]P(T)(1-T)^{i-1}/(1-qT)$. This triangular system
gives existence, uniqueness and $p_0$. Changing variables $T=v/(1+v)$
in the coefficient residue, with $dT=dv/(1+v)^2$, gives \eqref{eq:norm}.

Write $L(T)=y(1-T)+xT$ and
$\mathcal A(F)=[T^N]F(T)L(T)^n/((1-T)(1-qT))$.
Upon transforming $x,y$, the linear form becomes $sT L(1/(qT))$.
The sum of the residues of the transformed integrand
\[
 \frac{P(T)(sT)^n L(1/(qT))^n}{T^{N+1}(1-T)(1-qT)}\,dT
\]
at $0,1,1/q,\infty$ is zero. The residues at $1$ and $1/q$ are
$P(1)((x+ay)/s)^n/a$ and $-s^DP(1/q)x^n/a$, respectively.
At infinity the substitution $u=1/(qT)$ gives $-\mathcal A(P^*)$
where $P^*(u)=(su)^DP(1/(qu))$. Thus
\[
 W^{\sigma_q}=(1-P(1))((x+ay)/s)^n+s^DP(1/q)x^n+a\mathcal A(P^*).
\]
The exponents of $P^*$ lie between $2-d$ and $D\le N$. On Laurent
polynomials supported in $[2-d,N]$ the map $\mathcal A$ is injective.
Indeed the lowest term $cT^k$ contributes the first nonzero weight
$d+k\ge2$, with coefficient $c\binom{n}{d+k}$. Comparing weight one
with $\eps W$ yields $P(1)=1$, and weight zero gives $s^DP(1/q)=\eps$.
Injectivity now gives $P^*=\eps P$. Since $p_0\ne0$, the degree is $D$.
\end{proof}

Under RH the reciprocal pairing $\alpha\mapsto1/(q\alpha)$ is
conjugation. Consequently the monic polynomial with those zeros is real,
and $P(1)=1$ makes $P$ real. Equation~\eqref{eq:def} makes $W$ real too.
If $q>1$, each real zero is less than $1$ and each nonreal pair gives a
positive factor at $1$. The leading coefficient is therefore positive.
By \eqref{eq:fe},
\begin{equation}\label{eq:negative}
 q>1,\ \eps=-1,\ \text{RH}\quad\Longrightarrow\quad p_0<0.
\end{equation}

\begin{lemma}\label{lem:descent}
Suppose $q>1$, $W$ is even in $y$ and $d\ge4$. Then
\[
 W^*=\frac{(\partial_x^2+a^{-1}\partial_y^2)W}{n(n-1)}
\]
is normalized of degree $n-2$, sign $\eps$ and first weight $d-2$. It is
even in $y$ and satisfies RH exactly when $W$ does.
\end{lemma}

\begin{proof}
In coordinates $X=x$, $Y=\sqrt a\,y$ the operator in the numerator is
the ordinary Laplacian, and the MacWilliams substitution is orthogonal.
The hypothesis $A_2=0$ preserves normalization and the first new
coefficient is $d(d-1)A_d/(a n(n-1))$. Applying the operator to
\eqref{eq:def} leaves the extraction index unchanged and yields
\begin{equation}\label{eq:desc}
 P_{W^*}(T)=a^{-1}(1-2T+qT^2)P_W(T).
\end{equation}
Indeed the candidate has degree $D+2\le N$, so uniqueness applies.
Both added roots $(1\pm i\sqrt a)/q$ lie on the circle.
\end{proof}

For the rows of \eqref{eq:angles}, the reflection in scaled coordinates
takes the polar angle $t$ to $j\pi/m-t$. The restriction of $\Phi_\ell$
to the unit circle is $\cos(\ell t)$, in agreement with the generator
formula in \cite[Proposition~2.1]{KY}. Thus $G$ is fixed and $\Phi_m$
changes sign. In even degree $n$ a basis of the negative part is
\begin{equation}\label{eq:basis}
 H_\ell=G^{(n-\ell)/2}\Phi_\ell,\qquad
 \ell=m,3m,5m,\ldots,\quad\ell\le n.
\end{equation}
Indeed the odd powers of $\cos(mt)$ expand triangularly in the odd
multiples of $mt$ with nonzero diagonal. Restriction to the circle is
injective on forms of fixed degree. The space vanishes for $n<m$ and
for odd $n$. The Laplacian sends $G^r\Phi_\ell$ to
$4r(r+\ell)G^{r-1}\Phi_\ell$ for $r>0$ and kills $\Phi_\ell$, so
descent stays in the indicated module.

Iteration ends at first weight two in degree $n'=n-d+2$. If $d\ge4$,
then $D\ge0$ implies $n'\ge d\ge4$. In particular descent cannot end at
the quadratic exception.

\section{Odd moments and the sharp bound}\label{sec:mom}

Assume $d=2$ and $W$ is even in $y$. Denote the zeros of $P$ with
multiplicity by $\alpha_1,\ldots,\alpha_{n-2}$ and put
$\beta_j=\alpha_j^{-1}-1$. The right side of \eqref{eq:norm} divided by
$p_0$ is
\[
 \frac{\prod_{j=1}^{n-2}(1-\beta_jv)}{(1+v)^{n-1}(1-av)}.
\]
It has constant term one and no odd terms up to degree $n-2$. Its formal
logarithm has the same odd vanishing. Comparing coefficients gives
\begin{equation}\label{eq:mom}
 \sum_{j=1}^{n-2}\beta_j^k=a^k-(n-1)
 \qquad(1\le k\le n-2,\ k\text{ odd}).
\end{equation}
For odd $n$ the last identity uses $A_n=0$. Under RH, $|\beta_j+1|=s$.
For $q>1$ the triangle inequality and $a=(s-1)(s+1)$ give
\begin{equation}\label{eq:ineq}
 (s-1)^k\le n-2+\frac{n-1}{(s+1)^k}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:upper}]
First take $d=2$, $q\ge q_0$ and $n\ge5$. For the largest admissible
odd $k$, we have $(s-1)^k\ge 3^{k/2}>n-1$. In fact $k=3$ for
$n=5,6$, and for $n\ge6$ the estimate $3^{(n-3)/2}>n-1$ follows by
induction from $3\sqrt3>5$ and $\sqrt3(n-1)>n$. The right side
of \eqref{eq:ineq} is then less than $n-1$, a contradiction.

In degrees $3,4$, the first moment and RH yield
\[
 q-2=\sum_j\alpha_j^{-1}\le(n-2)s\le2s.
\]
Here the sum is real and the first inequality uses its modulus.
Since $q-2\ge2s$, equality requires $q=q_0$, $n=4$ and both reciprocal
roots equal to $s$. Normalization at $1$ gives $P=(1-sT)^2/3$.
Direct substitution gives $P_G=1$ and
$P_{G^2}=(1+(2-q)T+qT^2)/3$ for every $q>1$,
consistent with the genus-one range in \cite[\S5]{CI}.
Thus \eqref{eq:def} identifies $G^2$ in the equality case and $G$ in
degree two. For $d\ge4$ descent would end in degree at least four
with a nonreal pair from \eqref{eq:desc}. The only possible final
polynomial in that range has a double real root, which is impossible.
\end{proof}

For $m=12$, Theorem~\ref{thm:upper} applies since $8+4\sqrt3>q_0$.
For $m=8$, we have $s>13/5$ since $4+2\sqrt2>169/25$.
After descent, $n\ge8$ is even. Taking $k=n-3$ gives
$(s-1)^k>(8/5)^{n-3}>n-1$ by induction from $n=8$.
Again \eqref{eq:ineq} fails. This proves two rows of Theorem~\ref{thm:negative}.

\section{A forced zero in the order-ten module}\label{sec:tail}

For the rest of the proof of Theorem~\ref{thm:negative}, set
\[
 q=2+2/\sqrt5,\qquad t_*=\frac{\tan(\pi/20)}{\sqrt a}.
\]
By Lemma~\ref{lem:descent} it suffices to consider $d=2$ and even
$n\ge10$. Every member is divisible by $\Phi_{10}$, so
$W(1,t_*)=0$. We show that RH implies $|W(1,t_*)-1|<1$ for $n\ge100$.

\begin{lemma}\label{lem:log}
For $|\beta+1|=s$ one has
\begin{equation}\label{eq:log}
 \log|\beta|\ge-\frac1{20}-\frac49\Re\beta+\frac1{96}\Re(\beta^3).
\end{equation}
\end{lemma}
\begin{proof}
Write $x=\Re\beta$. Then $-s-1\le x\le s-1$,
$|\beta|^2=a-2x$ and $\Re(\beta^3)=4x^3+6x^2-3ax$.
The difference between the two sides of \eqref{eq:log} is
\[
 f(x)=\tfrac12\log(a-2x)+\tfrac1{20}
       +(\tfrac49+\tfrac a{32})x-x^2/16-x^3/24.
\]
The sign of its derivative is that of
\[
 288(a-2x)f'(x)=
 72x^3+(72-36a)x^2-(256+54a)x+128a+9a^2-288.
\]
For all computations in this section we enclose $a,s$ by squaring the bounds
\begin{equation}\label{eq:boxes}
 \begin{aligned}
  1.894427190999915&<a<1.894427190999916,\\
  1.701301616704079&<s<1.701301616704080.
 \end{aligned}
\end{equation}
Substitution into the cubic gives the following signs at the interval endpoints. All decimals here denote rational numbers.
\[
\begin{array}{ccc}
\text{interval}&\text{left}&\text{right}\\ \hline
(-2.238881,-2.238880)&-&+\\
(-0.036875,-0.036874)&+&-\\
(2.222968,2.222970)&-&+
\end{array}
\]
These are all three roots and the last lies outside the domain.
At $-s-1$, throughout the first interval and at $s-1$, respectively,
rational interval evaluation gives lower bounds $0.04848$, $0.00268$
and $0.00327$ for $f$. These cover every possible minimum.

For reproducibility, apply \eqref{eq:boxes} to the displayed formula
for $f$, bounding each power by interval multiplication and the logarithm
by monotonicity. At either endpoint $y\ge1$ of a logarithm argument use
$z=(y-1)/(y+1)$ and
\[
 0\le\log y-2\sum_{r=0}^{119}\frac{z^{2r+1}}{2r+1}
 \le \frac{2z^{241}}{241(1-z^2)}.
\]
This is the geometric bound for the omitted series. For $0<y<1$
use $-\log(1/y)$. This proves \eqref{eq:log}.
\end{proof}

\begin{proposition}\label{prop:tail}
In the order-ten module RH is impossible for $d=2$ and $n\ge100$.
\end{proposition}
\begin{proof}
Put $D=n-2$ and
\[
 L=\frac{553}{1440},\qquad C_0=\frac{125}{288}-\frac{4a}{9}+\frac{a^3}{96}.
\]
Under RH, summing \eqref{eq:log} and using \eqref{eq:mom} at $k=1,3$
gives $\sum_j\log|\beta_j|\ge LD+C_0$. Since $P(1)=1$,
\[
 |p_0|=\prod_j|\beta_j|^{-1}\le e^{-LD-C_0}.
\]
For $|T|=\rho=1/3$, write $A=1+q\rho^2$. The arithmetic mean of
$|1-T/\alpha_j|^2$ is $A-2(q-2)\Re(T)/D$, by the first moment.
The geometric mean bound gives
\[
 |P(T)|\le |p_0|\left(A+\frac{2\rho(q-2)}D\right)^{D/2}
 \le |p_0|A^{D/2}\exp\left(\frac{\rho(q-2)}{A}\right).
\]
Because $\rho<1/q$ and $0<t_*<1$, Cauchy's estimate in
\eqref{eq:def} gives
\[
 |W(1,t_*)-1|
 \le\frac{a\rho^2(1+2t_*)^n}{(1-\rho)(1-q\rho)}
       \max_{|T|=\rho}|P(T)|
 \le C B^n,
\]
where $t_*+(1-t_*)\rho=\rho(1+2t_*)$ and
\[
 B=e^{-L}\sqrt A\,(1+2t_*),\qquad
 C=\frac{a\rho^2}{(1-\rho)(1-q\rho)A}
       \exp\left(2L-C_0+\frac{\rho(q-2)}A\right).
\]
For $u=\pi/20$ use $\pi<22/7$, $\sin u<u$, $\cos u>1-u^2/2$ and
$\sqrt a>11/8$ to get $t_*<1120/9679<29/250$.
Using \eqref{eq:boxes} gives $C<34$ and $A e^{-2L}<(7831/10000)^2$.
To check both rational comparisons one may use, at each nonnegative
exponent $v<102$,
\[
 0\le e^v-\sum_{j=0}^{100}v^j/j!
 \le \frac{v^{101}}{101!(1-v/102)}
\]
and take reciprocals for negative arguments. Consequently
$B<(7831/10000)(1+58/250)<193/200$ and
$CB^n<34(193/200)^{100}<1$. This contradicts $W(1,t_*)=0$.
\end{proof}

\section{Exact separation in the remaining degrees}\label{sec:finite}

For even $10\le n\le98$ put $h=n/2-2$. Let $U_k$ be the Chebyshev
polynomial of the second kind and set
\[
 F_W(X)=\sum_{k=0}^h p_k s^{-k}U_{h-k}(X),\qquad
 D_r(W)=\frac{F_W^{(r)}(1)}{2^r r!}.
\]
The negative sign in \eqref{eq:fe} gives
\begin{equation}\label{eq:trace}
 P(u/s)=(1-u^2)u^h F_W\big((u+u^{-1})/2\big),
\end{equation}
since each $U_{h-k}$ multiplied by the prefactor gives
$u^k-u^{2h+2-k}$ and the middle coefficient vanishes.
Under RH all roots of $F_W$ lie in $[-1,1]$, and its leading coefficient
$2^h p_0$ is negative by \eqref{eq:negative}. Expanding the factorization
of $F_W(1+v/2)$ shows that
\begin{equation}\label{eq:cone}
 D_r(W)\le0\quad(0\le r\le h),\qquad -p_0(W)>0.
\end{equation}

To work on a vector space, extend the first-weight-two formulas linearly
to all degree-$n$ forms in $\M_{10}^-$. Explicitly,
\begin{align}
 p_k&=\sum_{\substack{2\le i\le k+2\\ i\ {\rm even}}}
 \frac{A_i}{a\binom ni}\left(\binom{k+1}{i-1}-q\binom{k}{i-1}\right),
 \label{eq:pk}\\
 D_r&=\sum_{k=0}^h p_ks^{-k}\binom{h-k+r+1}{2r+1}.
 \label{eq:dr}
\end{align}
We use zero for out-of-range binomial coefficients. For \eqref{eq:pk}
substitute $v=T/(1-T)$ in \eqref{eq:norm} with $d=2$. For
\eqref{eq:dr} take $[v^r]$ in the generating function
$\sum_{j\ge0}U_j(1+v/2)t^j=((1-t)^2-vt)^{-1}$.
Only on normalized forms with actual $d=2$ do we need the zeta
interpretation of these linear functionals.

\begin{lemma}[Finite certificate]\label{lem:finite}
In each indicated even degree there exist positive real numbers
$\lambda_r$ indexed by the set $S_n$ of Table~\ref{tab:support} such that
\begin{equation}\label{eq:certificate}
 \sum_{r\in S_n}\lambda_r D_r=-p_0
 \qquad\text{on the entire degree-$n$ component of }\M_{10}^-.
\end{equation}
\end{lemma}

\begin{table}[htbp]
\centering
\caption{Derivative indices in increasing order. Each range includes
every even degree between its endpoints.}\label{tab:support}
\small
\begin{tabular}{@{}rl@{\qquad}rl@{\qquad}rl@{}}
\toprule
$n$ & $S_n$ & $n$ & $S_n$ & $n$ & $S_n$\\
\midrule
10--28 & $0$     & 50--54 & $0,5,6$ & 70 & $4,5,8,9$\\
30 & $2,3$       & 56 & $0,4,6$ & 72--78 & $5,6,9,10$\\
32 & $1,3$       & 58 & $0,1,6$ & 80 & $5,6,10,11$\\
34--36 & $2,3$   & 60 & $0,6,7$ & 82--86 & $6,7,10,11$\\
38 & $3,4$       & 62 & $3,5,7$ & 88 & $6,7,11,12$\\
40 & $2,4$       & 64 & $0,4,7$ & 90 & $0,7,8,11,12$\\
42--44 & $3,4$   & 66 & $0,3,7$ & 92--94 & $0,7,8,12,13$\\
46 & $4,5$       & 68 & $0,7,8$ & 96 & $0,8,9,12,13$\\
48 & $0,5$       &    &         & 98 & $0,8,9,13,14$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof by exact computation]
Use the basis \eqref{eq:basis} in increasing order of $\ell=10,30,\ldots$
up to $n$. In this basis let $M$ have columns $(D_r(H_\ell))_\ell$
for $r\in S_n$ in increasing order, and let $b=(-p_0(H_\ell))_\ell$.
There are as many columns as rows. Write $M_r$ for $M$ with column $r$
replaced by $b$, using the derivative index as column label.
The finite assertions and their counts are
\[
\begin{array}{c|rrrrr|r}
 n&10\text{--}28&30\text{--}48&50\text{--}68&70\text{--}88&90\text{--}98&
 \text{total}\\ \hline
 \det M>0&10&10&10&10&5&45\\
 \det M_r>0&10&20&30&40&25&125
\end{array}
\]
Here is a complete algorithm for the sign checks. All arithmetic before
the final interval evaluations takes place modulo $5s^4-20s^2+16$ over
$\Q$, with $q=s^2$, $a=s^2-1$ and $s^{-1}=5s/4-5s^3/16$.
\begin{enumerate}
\item For each even $n=10,12,\ldots,98$ and each basis index $\ell$, use
\[
 A_{2i}(H_\ell)=a^i\sum_{j=0}^i(-1)^j
 \binom{\ell}{2j}\binom{(n-\ell)/2}{i-j}.
\]
Compute $p_k$ for $0\le k\le h$ by \eqref{eq:pk} and then the entries
by \eqref{eq:dr}. Check $p_0(H_\ell)=(n-\ell^2)/(n(n-1))$.
\item Expand each determinant by permutations, reducing powers by
$s^4=4s^2-16/5$. The largest matrices are $5$ by $5$.
\item Bisect $[17/10,171/100]$ exactly $512$ times, retaining the sign
change of $5x^4-20x^2+16$. Its derivative $20x(x^2-2)$ is positive
there, so this isolates the required $s$. Evaluate each reduced cubic
by interval Horner evaluation on the resulting rational interval.
In all $170$ cases the lower endpoint is positive.
\end{enumerate}
Cramer's rule now gives $\lambda_r=\det M_r/\det M>0$. Since the
equations hold on a basis, they hold on the full component.
\end{proof}

This is the computer-assisted part of the argument. Table~\ref{tab:support}
contains all information needed to regenerate the multipliers.
A second verification \cite{data} checks the stored multipliers directly
by substitution in \eqref{eq:certificate}, with rational intervals for
their signs. No numerical choice of candidate enumerators is required.

\begin{proof}[Completion of Theorem~\ref{thm:negative}]
For $m=10$ the two sides of \eqref{eq:certificate} have incompatible
signs by \eqref{eq:cone}. This excludes all $45$ degrees below $100$
after descent. Proposition~\ref{prop:tail} covers the rest, and the
other two rows were proved in Section~\ref{sec:mom}.
\end{proof}

\appendix
\section{A finite criterion in weight coefficients}\label{sec:criterion}

Chinen asks for an equivalent condition for invariant polynomials to
satisfy RH \cite[Problem~4.4]{C1}. For low-genus conditions see
\cite{CI}. Here is an application of the classical Hermite--Sylvester
criterion \cite{N} in arbitrary degree, with a second quadratic form to
enforce interval support. We allow both signs and all $q>0$, $q\ne1$,
with $d\ge2$, dropping the evenness assumption.

First reject any nonreal $A_i$, by the reality consequence of
Lemma~\ref{lem:fe}. For real data compute $P$ from \eqref{eq:norm},
or explicitly for $0\le k\le n-d$ by
\[
 p_k=\sum_{i=d}^{d+k}\frac{A_i}{a\binom ni}
 \left(\binom{k+d-1}{i-1}-q\binom{k+d-2}{i-1}\right).
\]
Indeed the inverse substitution gives
$P(T)\equiv(1-qT)\sum_{i=d}^n b_i T^{i-d}(1-T)^{-i}\pmod{T^{N+1}}$.
Put $Q(z)=P(z/s)$, $D=\deg P$, and remove the forced factors
\[
 B(z)=(z-1)^{(1-\eps)/2}(z+1)^{(1-\eps(-1)^D)/2}.
\]
By \eqref{eq:fe}, $Q(z)=\eps z^DQ(1/z)$, so $Q/B$ is reciprocal of
even degree $2g$. Thus $Q(z)/B(z)=z^g F(z+z^{-1})$ for a unique real
polynomial $F$ of degree $g$. Indeed each $z^j+z^{-j}$ is a monic
polynomial of degree $j$ in $z+z^{-1}$ for $j\ge1$.

If $g=0$, RH holds. Otherwise let $s_k$ be the Newton sums of the roots of
$F$, with multiplicity and $s_0=g$, calculated from its coefficients.

\begin{proposition}
For $g>0$ and real data as above, RH holds exactly when both real
symmetric matrices
\[
 H=(s_{i+j})_{0\le i,j<g},\qquad K=(4s_{i+j}-s_{i+j+2})_{0\le i,j<g}
\]
are positive semidefinite.
\end{proposition}

\begin{proof}
Both solutions of $z+z^{-1}=x$ have modulus one exactly for
$x\in[-2,2]$. For the distinct roots $\xi_j$ of $F$ with multiplicities
$\mu_j$, the quadratic forms on coefficient vectors of real polynomials
$f$ of degree $<g$ are
\[
 \sum_j\mu_j f(\xi_j)^2,\qquad
 \sum_j\mu_j(4-\xi_j^2) f(\xi_j)^2.
\]
They are nonnegative for roots in the interval. If a nonreal conjugate
pair occurs, interpolate $i,-i$ at that pair and zero elsewhere. The
interpolant of degree less than the number of distinct roots is real by
conjugation and uniqueness, and the first form is negative. Once all roots
are real, interpolation of one at any chosen root and zero elsewhere
in the second form forces $4-\xi_j^2\ge0$ at that root.
\end{proof}

This test accommodates repeated roots and extra endpoint factors.
For real algebraic input it is an exact decision procedure, for instance
by checking all principal minors of the two matrices.

\clearpage
\section*{Verification and acknowledgments}
The archived programs \texttt{verify\_c18\_tail.py} and
\texttt{verify\_c18\_finite.py} in \cite{data} use the Python standard
library. The first checks the rational estimates of
Section~\ref{sec:tail}. The second reads
\texttt{c18\_finite\_certificates.json} in the same directory and checks all
$125$ multiplier signs and all $125$ basis identities.
The companion script \texttt{verify\_determinants.py} reproduces the
determinant check in Section~\ref{sec:finite}. It uses the triangular equations of Lemma~\ref{lem:fe} and the recurrence
for $U_j$ as an alternative to \eqref{eq:pk}--\eqref{eq:dr}.

AI tools, including OpenAI ChatGPT, were used in developing the arguments,
preparing the manuscript, and auditing the algebra, computations, and
references, under the direction of Christopher D. Long.

\end{document}